\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[margin=27mm,top=24mm,bottom=26mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,bm}
\usepackage{newtxtext,newtxmath}
\usepackage{microtype,booktabs,enumitem,xcolor}
\definecolor{accent}{HTML}{14625D}
\usepackage[unicode,colorlinks=true,linkcolor=accent,citecolor=accent,urlcolor=accent,bookmarksnumbered]{hyperref}
\usepackage{titlesec}
\titleformat{\section}{\large\bfseries\color{accent}}{\thesection}{.65em}{}
\titleformat{\subsection}{\normalsize\bfseries\color{accent}}{\thesubsection}{.6em}{}
\setlist{topsep=.25em,itemsep=.25em}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}

\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\Cov}{Cov}

\newcommand{\E}{\mathbb E}

\newcommand{\PP}{\mathbb P}
\newcommand{\ind}{\mathbf 1}
\newcommand{\op}{\mathrm{op}}

\newcommand{\msc}[1]{\noindent{\small\textbf{Mathematics Subject Classification (2020).} #1.}\par\medskip}
\newcommand{\axiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\head}[2]{
\noindent{\small\color{accent}\textbf{PREPRINT}\hfill 15 December 2026}\par
\noindent\textcolor{accent}{\rule{\linewidth}{.7pt}}\par\medskip
{\noindent\LARGE\bfseries #1\par}\smallskip
{\noindent\textbf{Wentao Meng}, contributor\quad
\href{https://orcid.org/0009-0009-7776-1266}{\small ORCID 0009-0009-7776-1266}\par}
\medskip\noindent\textbf{Abstract.} #2\par\medskip}
\newcommand{\disclosure}{\section*{Disclosure}
OpenAI Codex was the principal tool for mathematical exploration and manuscript preparation. This text is primarily AI-generated. The contributor has checked and understood parts of the work. No independent peer review is claimed.}
\hypersetup{pdftitle={Adaptive block-energy tests for high-dimensional functional white noise},pdfauthor={Wentao Meng (contributor)}}
\begin{document}
\head{Adaptive block-energy tests for high-dimensional functional white noise}{We study serial uncorrelatedness of a stationary Gaussian process with $p$ Hilbert-valued components observed in full at $n$ times. For a known lag window $L$, the minimax squared Hilbert--Schmidt energy in the largest $s$ lagged covariance blocks has order $(s/n)\log(1+p\sqrt L/s)$ under finite-range dependence and spectral bounds. A single test attains this order without knowing $s$. Adapting to $L$ over a broad range replaces $\sqrt L$ by $\sqrt{L\log\log n}$. Under exponential strong mixing the effective window for all positive lags has order $\log n$. We prove lower bounds using random partial matchings on lag sets with bounded additive energy.}
\msc{62M10, 62G10, 62R10}

\section{Model and scope}
Chang, Jiang, Qiao and Yang \cite{chang} study high-dimensional functional white noise under general observation error and discuss lag choice and sensitivity to sparse and dense alternatives. We consider the related minimax problem of testing aggregated block energy in a Gaussian experiment with complete curves. The signal unit is an entire component-pair covariance at one lag. An isolated peak within a covariance surface can have small energy. Our tests therefore address a different loss from pointwise peak detection. The transition in the separation rate is related to sparse quadratic functional testing in Gaussian sequences \cite{cct}, but stationary alternatives require control of the full time-series likelihood.

Observe $X_1,\ldots,X_n$ from a centered stationary Gaussian process with $p\ge2$ components in a nonzero real separable Hilbert space $\mathcal H$. Write
\[
 \Gamma_{h,ij}=\E(X_{t+h,i}\otimes X_{t,j}),\quad
 E_s(L)=\sup_{\substack{I\subseteq\{1,\dots,L\}\times[p]^2\\ |I|\le s}}
       \sum_{(h,i,j)\in I}\|\Gamma_{h,ij}\|_{\rm HS}^2 .
\]
Here $h\ge1$ and $L=\infty$ is allowed. The tensor is a rank-one operator and $\rm HS$ denotes the Hilbert--Schmidt norm. The null is that every positive-lag covariance is zero, equivalent here to independence over time. Assume $\log p\le C_0\sqrt n$. In our first experiment assume, for every finite time interval $I$ and every $i$,
\begin{equation}\label{spec}
 \|\Cov((X_t)_{t\in I})\|_{\op}\le K,\qquad
 \big\|(\E\langle X_{t,i},X_{u,i}\rangle)_{t,u\in I}\big\|_{\op}\le K,
 \qquad K\ge2 .
\end{equation}
The second bound controls the trace covariance in time. No eigenvalue decay is imposed. Contemporaneous covariance may be singular.

For $x\ge1$ set
\[
 B(L,s,x)=\frac{s}{n}\log\left(1+\frac{p\sqrt{Lx}}{s}\right).
\]
Throughout, $\alpha,\beta>0$, $\alpha+\beta<1$, are fixed. An upper bound at rate $B$ means size at most $\alpha$ and type II error at most $\beta$ whenever $E_s(L)\ge CB$. A lower bound means that every level-$\alpha$ test has type II error greater than $\beta$ at some alternative with $E_s(L)\ge cB$. Constants may depend on the fixed class parameters and errors. Statements are for all sufficiently large $n$.

\begin{theorem}[Finite range]\label{finite}
Impose \eqref{spec} and $\Gamma_{h,ij}=0$ for $h>L$.
\begin{enumerate}[label=(\roman*)]
\item For a known $1\le L\le n/16$, the rate is $B(L,s,1)$ for every $s\ge1$. A single test attains the upper bounds.
\item For unknown $L$ in
\begin{equation}\label{range}
 (\log n)^4\le L\le n/(64x_n^2),\qquad x_n=\log\log n ,
\end{equation}
one test attains $B(L,s,x_n)$ for every $L,s$. For any table of sparsities $s_L$ prescribed on all dyadic $L$ in \eqref{range}, the lower bound at $B(L,s_L,x_n)$ holds at some such $L$, even if the table is known.
\end{enumerate}
In both cases the lower bounds already hold with at most $s$ nonzero blocks.
\end{theorem}

For the second experiment, let $\alpha_{\rm mix}(h)$ be the supremum of $|\PP(A\cap B)-\PP(A)\PP(B)|$ over events in the past up to time $t$ and the future from time $t+h$ onwards. Instead of finite range and \eqref{spec}, require
\begin{equation}\label{mix}
 \alpha_{\rm mix}(h)\le A e^{-bh},\qquad
 \|\Cov(X_0)\|_{\op}\le K,\qquad\max_i\E\|X_{0,i}\|^2\le K
\end{equation}
for fixed $A,b>0$. Now $L$ specifies the signal window only. Set
$L_e=L\wedge\lceil\log n\rceil$ and $x(u)=1+\log(1+\log u)$.
\begin{theorem}[Exponential mixing]\label{infinite}
Under \eqref{mix}, for any known $L$ including infinity, the rate is $B(L_e,s,1)$ with one test for all $s$. For total energy over all positive lags the rate is $p\sqrt{\log n}/n$.

One test without knowledge of either $L$ or $s$ attains $B(L_e,s,x(L_e))$ for all $L,s$. For each $M=M_n\to\infty$ with $M\le c_b\log n$, $c_b=\min(1/2,1/(8b))$, and any assignment of $s_L$ on all dyadic $L\in[\sqrt M,M]$, the lower bound at $B(L,s_L,x(L))$ holds at some such $L$.
\end{theorem}
The adaptation lower bounds apply to the family of windows, with no extra charge for a single predetermined window. For dense alternatives adaptation costs a factor of order $\sqrt{\log\log n}$ in Theorem~\ref{finite}(ii) and $\sqrt{\log\log\log n}$ on the largest scales in Theorem~\ref{infinite}.

\section{A screening and validation test}
Use three segments of length $N=\lfloor n/4\rfloor$ separated by gaps of $\lfloor n/8\rfloor$ unused observations. For a candidate window $H\le n/8$ and $a=(h,i,j)$ with $h\le H$, form in each segment
\[
 Z_a=\frac{1}{\sqrt{N-h}}\sum_{t=1}^{N-h}X_{t+h,i}\otimes X_{t,j},
 \qquad \mu_a=\sqrt{N-h}\,\Gamma_{h,ij}.
\]
Use superscripts $1,2,3$ for the segments. The vector $Z$ lies in the Hilbert direct sum of the block spaces.
\begin{lemma}\label{con}
Under \eqref{spec}, for deterministic $w$ in the direct sum and $x\ge1$,
\begin{align*}
 \|\Cov(Z)\|_{\op}&\le C,\\
 \PP\{|\langle w,Z-\mu\rangle|>C\|w\|(\sqrt x+\sqrt{H/n}\,x)\}&\le2e^{-x},\\
 \PP\{\|Z_a-\mu_a\|>C(\sqrt x+x/\sqrt n)\}&\le e^{-x}.
\end{align*}
\end{lemma}
\begin{proof}
First project to finite dimension. The unsymmetrized matrix of the Gaussian quadratic form for $w$ has disjoint time shifts, with spatial blocks $w_{h,ij}/\sqrt{N-h}$. Its Hilbert--Schmidt norm is $\|w\|$ and its operator norm is bounded by $\sum_h\|w_h\|/\sqrt{N-h}\lesssim\sqrt{H/n}\|w\|$. Symmetrization preserves the bounds, and multiplication on both sides by the covariance square root costs at most $K$. After diagonalization the centered form is $\sum b_i(g_i^2-1)$ with independent standard normals. It has variance $2\sum b_i^2$ and log moment generating function at most $Ct^2\sum b_i^2$ if $|t|\max|b_i|\le1/4$. Chernoff's inequality gives the first two claims.

For the last bound, denote the quadratic map by $Q(X)=Z_a$, and take an independent copy $X'$. Jensen bounds the centered $L^q$ norm for $q\ge2$ by $\|Q(X)-Q(X')\|_{L^q}$. With independent copies $A=(X+X')/\sqrt2$, $B=(X-X')/\sqrt2$, this difference consists of two cross terms. One is
\[
 U=m^{-1/2}\sum_{t=1}^m A_{t+h,i}\otimes B_{t,j},\qquad m=N-h.
\]
Conditionally on $A$, $U$ is Gaussian and $\E(\|U\|^2\mid A)\le K\sum_t\|A_{t+h,i}\|^2/m$ by the trace covariance bound. A Gaussian vector has $L^q$ norm at most $C\sqrt q$ times its $L^2$ norm by Minkowski on coordinate squares. The stacked $A$ coordinates have covariance trace at most $Km$ and norm at most $K$. Applying the preceding quadratic bound to their squared length and integrating yields an $L^q$ length bound $C(\sqrt m+\sqrt q)$. Thus $\|U\|_{L^q}\le C(\sqrt q+q/\sqrt m)$, and likewise for the other term. Take $q=\max(x,2)$ and apply Markov. Orthogonal projection decreases both bounds in \eqref{spec}, the second in positive semidefinite order. Gaussian moment finiteness permits passage to the Hilbert limit.
\end{proof}

\subsection{The statistic}
Take just $H=L$ in Theorem~\ref{finite}(i). In (ii) use the smallest dyadic majorant of each possible $L$. With $J$ candidate windows write $x_0=\log(8J/\alpha)$. For $l=0$ take all blocks, and for $1\le l\le n$ set
\[
 I_l=\{a:\|Z_a^1\|^2>l\},\quad w_a=Z_a^2\ind_{\{a\in I_l\}},\qquad
 x_l=x_0+2\log(1+l),\quad b_l=\sqrt{x_l}+\sqrt{H/n}\,x_l ,
\]
where the last three definitions also apply at zero. Reject if, for some $H,l$,
\[
 T_{H,l}=\sum_{a\in I_l}\langle Z_a^2,Z_a^3\rangle>C_K b_l\|w\|.
\]
Here $C_K$ is the directional constant in Lemma~\ref{con}. Under the null, condition on the first two segments and apply the lemma and $\sum_{l\ge0}(1+l)^{-2}<2$.

\subsection{Power}
Under finite range the segments are independent. Write $S_l=\sum_{a\in I_l}\|\mu_a\|^2$ and $m_l=|I_l|$. Conditionally on selection,
\begin{equation}\label{var}
 \E(T_{H,l}\mid I_l)=S_l,\qquad
 \Var(T_{H,l}\mid I_l)+\E(\|w\|^2\mid I_l)\le C(S_l+m_l).
\end{equation}
Indeed the independent centered inner product has variance bounded by the covariance operator norm times its trace, and the trace per block is bounded by the lemma. In detail, if $\Sigma_l$ denotes the restriction of $\Cov(Z)$ to the selected blocks and $\mu_l$ the restricted mean, expanding the inner product of two independent copies gives
\[
 \Var(T_{H,l}\mid I_l)=2\langle \mu_l,\Sigma_l\mu_l\rangle+\tr(\Sigma_l^2)
 \le C S_l+\|\Sigma_l\|_{\op}\tr\Sigma_l .
\]
The latter trace is at most $C m_l$ by integration of the block tail. For $S_l\ge1$, Chebyshev and Markov imply conditional failure probability at most $\beta/2$ if
\begin{equation}\label{power}
 S_l\ge C_\beta(b_l^2+b_l\sqrt{m_l}).
\end{equation}

Take $L\le H\le 2L$ and $D=p\sqrt{Hx_0}$. We have $\log(1+D)\gtrsim_\alpha x_0$ and $H/n\lesssim x_0^{-2}$, using \eqref{range} for the adaptive case. For $s>D$ take $l=0$. Then $b_0^2+b_0\sqrt{m_0}\lesssim D$ and $s\log(1+D/s)\asymp D$. Since $S_0\gtrsim n E_s(L)$, \eqref{power} follows for a sufficiently large separation constant.

For $s\le D$ take $l=\lceil C_1\log(1+D/s)\rceil=O(\sqrt n)$ with sufficiently large $C_1$. Each weak block with $\|\mu_a\|^2\le l/4$ has selection probability at most $Ce^{-cl}$ by Lemma~\ref{con}. Their expected selected count is at most $Cs^2/x_0$. Other selected blocks number at most $4S_l/l$. Among $s$ witness blocks for $E_s(L)$, any missed block satisfies $\|\mu_a\|^2\le2l+2\|Z_a^1-\mu_a\|^2$, giving expected lost energy at most $Csl$. Thus when $nE_s(L)\ge C_*sl$, with probability at least $1-\beta/2$,
\[
 S_l\ge c C_*sl,\qquad m_l\le4S_l/l+C_\beta s^2/x_0 .
\]
Here $b_l^2\lesssim x_0+\log^2(1+l)\lesssim x_0+l$, $sl\gtrsim\log(1+D)\gtrsim x_0$, and $b_ls/\sqrt{x_0}\lesssim sl$. In particular,
\[
 b_l\sqrt{m_l}\le 2b_l\sqrt{S_l/l}+C_\beta b_l s/\sqrt{x_0}.
\]
Relative to $S_l$, the first term is $O(C_*^{-1/2})$ and the second $O_\beta(C_*^{-1})$. Consequently \eqref{power} holds by increasing $C_*$. This argument allows additional weak or strong signals anywhere in the window.

\section{Lower bounds by random partial matchings}
Two ingredients control the higher terms in the exact likelihood ratio.
\begin{lemma}\label{energy}
A uniformly chosen $d$-subset $S$ of $m$ consecutive integers has probability at least $1/2$ of satisfying
\[
 \mathfrak E(S)=\#\{(a,b,c,e)\in S^4:a+b=c+e\}\le C(d^2+d^4/m).
\]
For two such good sets, with primed parameters for the second, the number $M_r$ of pairs of ordered $r$-tuples of equal sum, one tuple in each set, satisfies
\[
 M_r\le C(dd')^{r-1}\sqrt{(1+d^2/m)(1+d'^2/m')},\qquad r\ge2.
\]
\end{lemma}
\begin{proof}
Quadruples with $4,3,2,1$ distinct entries number at most $m^3,Cm^2,Cm^2,m$, respectively. The probability of including $k$ specified entries is at most $(d/m)^k$. Take expectations and use Markov. Fix the last $r-2$ entries of each tuple. By Cauchy--Schwarz, the number of choices of the two remaining pairs with the required sum difference is at most $\sqrt{\mathfrak E(S)\mathfrak E(S')}$.
\end{proof}
\begin{lemma}\label{perm}
Let $F$ be the number of fixed points of a word of length $b$ in independent uniform permutations on $a$ elements. Repetitions are allowed provided no letter occurs in both orientations. Then $\E\exp(\lambda F/b^4)\le1+C\lambda$ for $0\le\lambda\le c$ with absolute constants.
\end{lemma}
\begin{proof}
Invert letters as needed, so all are revealed forward. Each fixed point gives a closed path with at most $b$ vertices. Each vertex is in at most $b$ paths since every prefix acts bijectively. Greedy selection yields at least $F/b^2$ vertex-disjoint paths. For $j$ specified starting vertices with $jb\le a/2$, the probability of disjoint closed paths is at most $(2b^2/a)^j$. To see this, expose successive paths. Until a path hits an earlier path or repeats a vertex internally, the next input has not been exposed for the required permutation. At least $a-jb$ outputs remain. The chance of a first internal repetition is at most $2b/a$ per step. A hit on an earlier path excludes disjointness. Finish exposing each successful path before the next one. Closure requires an internal repetition, giving the asserted bound. If $a\ge t\ge C_1b^4$, choose $j=\lfloor t/(2b^2)\rfloor$. A union bound gives
$\PP(F\ge t)\le(2eb^2/j)^j\le e^{-c_1t/b^2}$. Integration proves the claim.
\end{proof}

\subsection{A stationary mixture}
Use scalar coordinates along one fixed unit vector. Split $2a$ components into two groups of size $a=\lfloor p/2\rfloor$. Let $x=1$, $m=L$ for a known window and use all lags $1,\dots,L$ as labels. For unknown range take $x=x_n$ and labels in $(L/2,L]$ at each dyadic $L$, so $m=L/2$. Put
\begin{align*}
 A_0&=a\sqrt{mx},\quad s_*=\min(s,\lfloor A_0\rfloor),\quad B_0=A_0/s_*,
 \quad l=1+\log B_0,\\
 d&=\min(s_*,\lceil\sqrt{mx}/l\rceil),\qquad q=\lfloor s_*/d\rfloor .
\end{align*}
Since $l\le B_0$, $d\ge s_*/a$, $1\le q\le a$, and $d\le m$ for these windows. Also
\begin{equation}\label{balance}
 s_*/2\le dq\le s_*,\quad s_* l\asymp nB(L,s,x),\quad d^2\le2+2mx/l^2.
\end{equation}
Draw $d$ labels conditioned on Lemma~\ref{energy}. For each selected $h$, take an independent uniform partial permutation matrix $P_h$ with $q$ ones, obtained by retaining $q$ uniform rows of a full uniform permutation. Set $\theta^2=\delta l/n$ for small fixed $\delta>0$. Within each group use marginal standard Gaussian white noise. Put the cross-covariance between the second group at $t+h$ and the first at $t$ equal to $\theta P_h$ at selected lags and zero otherwise. Any spare component is independent white noise. The cross-operator on the two-sided time axis has norm at most $\theta d$ as a sum of shifts. By \eqref{balance}, $\theta^2d^2\le 2\delta(l+mx/l)/n\le C\delta$, so $\theta d\le1/2$. This defines a compatible stationary Gaussian covariance with spectrum in $[1/2,3/2]$ on its scalar support, satisfying \eqref{spec}. Its $dq$ nonzero positive-lag blocks have total energy $dq\theta^2\asymp\delta B(L,s,x)$.

\subsection{The higher likelihood terms}
On the observed interval let $S_h$ shift by $h$ with zero padding,
$T=\theta\sum_{h\in S}S_h\otimes P_h$, and
$K_T=\left(\begin{smallmatrix}0&T^\top\\T&0\end{smallmatrix}\right)$.
Write $L_T$ for the likelihood ratio of covariance $I+K_T$ against the identity. For independent draws, possibly from different scales, Gaussian integration gives
\begin{equation}\label{det}
 \E_0 L_T L_{T'}=\det(I-K_TK_{T'})^{-1/2}
 =\det(I-TT'^\top)^{-1}
 =\exp\left\{\sum_{r\ge1}\frac{\tr((TT'^\top)^r)}r\right\}.
\end{equation}
Indeed the combined precision $(I+K_T)^{-1}+(I+K_{T'})^{-1}-I$ is positive definite, and multiplying on the two sides by the corresponding covariance matrices gives $I-K_TK_{T'}$. The diagonal blocks have equal determinants. The series converges absolutely, with nonnegative traces by entrywise nonnegativity.

Write $Z$ for the part $r\ge2$ of the exponent. A shift word has nonzero trace only for equal sums of lag labels and then trace at most $n$. Completing partial permutations can only increase spatial traces. Each completed word has length $2r$ and satisfies Lemma~\ref{perm}, since permutations in the two draws are independent. For $2Z$ the total weight after normalizing each fixed-point count by $(2r)^4$ is bounded by
\begin{align*}
 \omega&=2n\sum_{r\ge2}(2r)^4(\theta\theta')^r M_r/r\\
 &\le Cn\theta^2\theta'^2dd'\sqrt{(1+d^2/m)(1+d'^2/m')}.
\end{align*}
Here $(\theta d)(\theta'd')\le1/4$. By \eqref{balance},
$n\theta^4d^2(1+d^2/m)\le C\delta^2(l^2+mx^2)/n\le C'\delta^2$ since $l=O(\sqrt n)$ and the ranges ensure $mx^2=O(n)$. Taking the geometric mean gives $\omega=O(\delta^2)$. Jensen's inequality with these weights and Lemma~\ref{perm} yield
\begin{equation}\label{rest}
 \E(\exp(2Z)\mid S,S')\le1+C\delta^2
\end{equation}
without independence among words. To make this step explicit, index all balanced shift words by $w$ and write $r_w$ for their order. With $F_w$ the corresponding completed fixed-point count, the weights $c_w=2n(2r_w)^4(\theta\theta')^{r_w}/r_w$ sum to $\omega$. When $\omega>0$,
\[
 e^{2Z}\le \sum_w\frac{c_w}{\omega}\exp\left(\frac{\omega F_w}{(2r_w)^4}\right).
\]
Each conditional expectation on the right is at most $1+C\omega$, since the conditioning involved only the time labels. For $\omega=0$ we have $Z=0$.

\subsection{The overlap term}
The first term $Y$ in \eqref{det} vanishes for different dyadic windows. On the same scale,
$Y=\theta^2\sum_{h\in S\cap S'}(n-h)I_h$, where the independent counts $I_h$ of common ones satisfy
\[
 \E\binom{I_h}j=\frac{(q)_j^2}{j!(a)_j^2}\le(q/a)^{2j}/j!,
\]
with falling factorials. This follows by fixing the first matrix and requiring the second to contain $j$ specified entries. For $u=2\delta l$, the exponential moment is at most $\exp((q/a)^2(e^u-1))$. If $q>1$, $d<s_*$ implies $q/a\le l/B_0$, so $(q/a)^2(e^u-1)\le C\delta$. If $q=1$ the moment is exactly $1+a^{-2}(e^u-1)$. Hence in both cases the moment is bounded by $1+v$, with $v=C(q/a)^2(e^u-1)$. Before conditioning,
\[
 \E\binom{|S\cap S'|}{j}=\frac{(d)_j^2}{j!(m)_j}
 \le\frac{(d^2/m)^j}{j!}.
\]
Expanding in powers of $v$ gives
$\E(1+v)^{|S\cap S'|}\le\exp(d^2v/m)\le\exp(C\delta x)$
since $dq/a\le\sqrt{mx}/B_0$. Conditioning each draw on the good event multiplies the excess over one by at most four. Thus
\[
 \E e^{2Y}\le 1+4(\exp(C\delta x)-1).
\]
For a known window, Cauchy--Schwarz with \eqref{rest} bounds the mixture second moment by $1+C\delta$. For $J'\asymp\log n$ dyadic windows choose one uniformly and apply its assigned sparsity. Cross terms are at most $1+C\delta^2$ while same-scale terms are at most $C\exp(C\delta x_n)$. Thus the mixture second moment is bounded by $1+C\delta^2+C\exp(C\delta x_n)/J'$. For sufficiently small $\delta$, total variation is less than $1-\alpha-\beta$, proving both lower bounds.

\section{Exponential mixing and the effective window}
For jointly Gaussian vectors, the maximal absolute correlation of square-integrable functions is at most the maximal linear correlation. In finite dimension whiten on the supports, diagonalize the cross-correlation by singular value decomposition, and expand in orthonormal Hermite products. Each nonconstant matched product has multiplier bounded by the largest singular value. Conditional expectation on increasing finite-dimensional projections proves the separable case. With maximal correlation at most $\rho$, coordinatewise Cauchy--Schwarz gives for Hilbert-valued functions on the two sides
\[
 |\E\langle U,V\rangle-\langle\E U,\E V\rangle|
 \le\rho(\E\|U\|^2\,\E\|V\|^2)^{1/2}.
\]
The quadrant formula for correlated standard normals bounds linear correlation at lag $h$ by $\rho(h)=\min(1,2\pi A e^{-bh})$ under \eqref{mix}. This gives \eqref{spec} with a changed constant by summability, applying the displayed inequality also to coordinate inner products.

\subsection{Separated segments}
The two cuts separating segment one from the other two and segment two from three have maximal correlations at most $\rho_n\lesssim e^{-cn}$. For any first-segment random variable $0\le F\le1$,
\begin{align*}
 \E[F(T_{H,l}-S_l)^2]&\le C\E[F(S_l+m_l)]+o(1),\\
 \E[F\|w\|^2]&\le C\E[F(S_l+m_l)]+o(1).
\end{align*}
Indeed, compare with independent segments in \eqref{var}. Each term in the squared error consists of $F$ times two selection indicators and two centered block inner products $\langle Z_a^2,Z_a^3\rangle-\|\mu_a\|^2$. Separate segment one, then separate the last two by writing products of inner products as inner products of tensor products. Each error is $O(\rho_n n^2)$ by Lemma~\ref{con} and $\|\mu_a\|=O(\sqrt n)$. There are at most $p^4 n^2$ terms. The norm bound needs only one cut. For the first-segment event $\mathcal G$ of \eqref{power} and $S_l\ge1$, apply the two inequalities with $F=\ind_{\mathcal G}/S_l^2$ and $F=b_l^2\ind_{\mathcal G}/S_l^2$, respectively, defined as zero off the event. Both are bounded by one. For example, on $\mathcal G$,
\[
 b_l^2(S_l+m_l)/S_l^2\le C_\beta^{-1}+C_\beta^{-2}.
\]
The first weighted estimate controls the error of the statistic and the second controls the random threshold. Markov bounds the probabilities on $\mathcal G$ of a deviation above $S_l/2$ and of a threshold at least $S_l/2$, with sum at most $\beta/2$ by increasing the constant in \eqref{power}. The selection analysis is unchanged.

\subsection{Truncation and adaptation}
For $C_h$ the lag-$h$ covariance operator and $C_0$ the contemporaneous covariance, the correlation bound gives $C_h=C_0^{1/2}R_h C_0^{1/2}$ with $\|R_h\|_{\op}\le\rho(h)$, by extension of the bilinear form from the square-root ranges. The same representation holds blockwise with marginal covariances. Since $\tr C_0\le pK$, total energy at lag $h$ is at most $pK^2\rho(h)^2$, and each block contributes at most $K^2\rho(h)^2$. Beyond $H_0=\lceil C_b\log n\rceil$, $C_b>1+1/b$, the discarded top-$s$ energy is thus $o(\min(p,s)/n)$, and discarded total energy $o(p/n)$. For a known window use $H=\min(L,H_0)$. For total energy use all retained blocks. For adaptation scan $H=2^j\le2H_0$ with
\[
 x_l=\log(16/\alpha)+2\log(1+j)+2\log(1+l).
\]
The summable weights control size, and on rounding $\min(L,H_0)$ up, $x_0\asymp x(L_e)$, $H/n\lesssim x_0^{-2}$ and $\log(1+p\sqrt{Hx_0})\gtrsim x_0$. The preceding power calculation therefore applies.

For lower bounds restrict the construction to lags up to $\min(L,\lfloor c_b\log n\rfloor)$ for a known window, or mix dyadic windows in $[\sqrt M,M]$ using $x=x(M)$ throughout. There are $J'\asymp\log M$ windows with $x=\log J'+O(1)$ and $x\asymp x(L)$ on each. For total energy use $s\ge p\sqrt{\lfloor c_b\log n\rfloor}$. In all cases $\theta d\lesssim\sqrt\delta\,n^{-1/4}$ by \eqref{balance}. The past and future on the scalar support have marginal covariance at least $I/2$ and cross-operator norm at most $\theta d$. Their maximal correlation is at most $2\theta d$, first on finite blocks and then on half-lines. Testing on event indicators yields a mixing coefficient at most $\theta d/2$ up to the largest lag, and zero beyond it. Since $\exp(-bc_b\log n)\ge n^{-1/8}$ these processes satisfy \eqref{mix} for all large $n$. This completes the proof.

\disclosure

\end{document}